\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=1.9cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\title{Two additive agents with unequal budgets:\\ eight goods without a competitive equilibrium}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Two agents with additive values divide a set of indivisible goods, and each of them has a budget. A competitive equilibrium consists of prices and a division of all goods in which each agent receives a best bundle among those that the agent can afford. It was an open question whether an equilibrium exists for almost every ratio of the two budgets. For at most five goods this is known.

We give integer values for eight goods such that no competitive equilibrium exists for any budget ratio in the interval $[2,17/8]$. The same holds for all values that differ from these by less than $1/8$ per good.

For every number $m\ge8$ of goods there is therefore a nonempty open set of pairs of additive values without an equilibrium for any budget ratio in $[2,17/8]$. The proof is short and needs no computer. An independent check of all 256 divisions of the eight goods in exact rational arithmetic confirms it.
\end{abstract}

\section{Introduction}

A finite set $M$ of indivisible goods is divided between two agents. Agent $i$ has a positive value $v_i(g)$ for every good $g$ and the additive value $v_i(X)=\sum_{g\in X}v_i(g)$ for a bundle $X\subseteq M$. Agent 1 has the budget $r>0$ and agent 2 the budget 1. A \emph{competitive equilibrium at the ratio $r$} consists of prices $p(g)\ge0$ and a division of $M$ into $S$ for agent 1 and $T=M\setminus S$ for agent 2 such that, with $p(X)=\sum_{g\in X}p(g)$,
\begin{itemize}
\item $p(S)\le r$ and $p(T)\le1$,
\item every bundle $X$ with $v_1(X)>v_1(S)$ has $p(X)>r$,
\item every bundle $Y$ with $v_2(Y)>v_2(T)$ has $p(Y)>1$.
\end{itemize}
The budgets have no value of their own. If they are equal and there is only one good, there is no equilibrium, since the agent without the good can afford it. In \cite{bnt} it was asked whether equilibria exist for generic budgets, that is, whether small changes of the budgets restore existence. Different budgets also describe different entitlements of the agents.

\paragraph{Previous results.} For two agents with additive values an equilibrium exists if the budgets are close to equal but not equal, and for identical preferences at generic budgets \cite{bnt}. For three and four goods it exists for almost all ratios, also for monotone preferences \cite{bnt2,sh}. For five goods and monotone preferences that are not additive, generic budgets do not suffice \cite{bnt2}. Two agents with different additive values and arbitrary unequal budgets were left open in \cite{bnt} and, for five or more goods, in \cite{sh}. For at most five goods and generic values, existence for every ratio $r\ne1$ was proved with a computer in \cite{at}, and the same was conjectured there for every number of goods. With three additive agents and at least five goods an equilibrium can fail to exist for budgets near equality \cite{gr}, and with four or more additive agents for a set of budgets of positive measure \cite{sh}.

\paragraph{Results.} We show that for two additive agents and eight or more goods existence for almost every ratio does not hold. The goods are $a_1,a_2,b,c_1,c_2,d,x,f$, with the values in Table \ref{tab}. The agents differ only in their value for $f$.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccccc}
\toprule
 & $a_1$ & $a_2$ & $b$ & $c_1$ & $c_2$ & $d$ & $x$ & $f$\\
\midrule
$v_1$ & 24 & 24 & 27 & 18 & 18 & 15 & 14 & 50\\
$v_2$ & 24 & 24 & 27 & 18 & 18 & 15 & 14 & 64\\
\bottomrule
\end{tabular}
\caption{The values of the eight goods.}
\label{tab}
\end{table}

\begin{theorem}\label{main}
For the values in Table \ref{tab} there is no competitive equilibrium at any ratio $r$ with $2\le r\le17/8$. The same holds for all real values that differ from these by less than $1/8$ for every good and each agent.
\end{theorem}

\begin{corollary}\label{cor}
For every $m\ge8$ there is a nonempty open set of pairs of additive values on $m$ goods such that no competitive equilibrium exists at any ratio $r\in[2,17/8]$. The same holds with the interval $[8/17,1/2]$ in place of $[2,17/8]$.
\end{corollary}

In \cite{at} the Pareto optimal divisions are ordered by the value for agent 1, and each of them is an equilibrium for an interval of ratios. Conjecture 6 there says that the closures of the intervals of two consecutive divisions always meet, and Conjecture 7 says that for generic values an equilibrium exists at every $r\ne1$. By Corollary \ref{cor} neither of them holds for eight goods; see Section \ref{corproof}. The cases of six and seven goods are not covered here.

\section{Proof of Theorem \ref{main}}

Let $S$, $T$ and $p$ be an equilibrium at the ratio $r$. Then
\begin{equation}\label{all}
p(M)=p(S)+p(T)\le r+1 .
\end{equation}
Let $U=\{x,f\}$. We have $v_1(U)=64$ and $v_2(\{f\})=64$.

\paragraph{Two cases.} We claim that at least one of the following holds:
\begin{enumerate}
\item[(I)] $T=U$ or $v_1(T)>v_1(U)$;
\item[(II)] $T=\{f\}$ or $v_2(T)<v_2(\{f\})$.
\end{enumerate}
First let $f\in T$. All goods other than $f$ have a value of at least 14 for agent 1, and only $x$ has the value 14. So $T=\{f\}$, or $T=U$, or $v_1(T)>50+14=64$. Now let $f\notin T$. Then $v_1(T)=v_2(T)$. The values of $a_1,a_2,b,c_1,c_2,d$ are divisible by 3, and 14 leaves the remainder 2. So $v_1(T)$ leaves the remainder 0 or 2, whereas 64 leaves the remainder 1. Hence $v_1(T)=v_2(T)\ne64$, and one of the two inequalities holds.

\paragraph{Case (I) gives $r<2$.} First we show $p(U)\le1$. For $T=U$ this is the budget of agent 2. Otherwise $v_1(T)>v_1(U)$, so agent 1 prefers $M\setminus U$ to $S$. Then $p(M\setminus U)>r$, and \eqref{all} gives $p(U)<1$.

Let $A=\{a_1,a_2,d\}$ and $B=\{b,c_1,c_2\}$. Both have the value $63<64\le v_1(T)$ for agent 1, so agent 1 prefers $M\setminus A$ and $M\setminus B$ to $S$. Hence $p(M\setminus A)>r$ and $p(M\setminus B)>r$. The sets $A$, $B$ and $U$ form a partition of $M$, so the sum of these two prices is $p(M)+p(U)$. Therefore
\[2r<p(M)+p(U)\le(r+1)+1,\]
and $r<2$.

\paragraph{Case (II) gives $r>17/8$.} Here $v_2(T)\le64$. So agent 2 prefers every bundle of value above 64 to $T$, and every such bundle costs more than 1. This applies to the 17 bundles in Table \ref{pack}, counted with multiplicity.

\begin{table}[ht]
\centering
\begin{tabular}{lcc}
\toprule
Bundle & Multiplicity & Value $v_2$\\
\midrule
$\{c_1,c_2,d,x\}$ & 5 & 65\\
$\{a_1,a_2,c_1\}$ & 2 & 66\\
$\{a_1,a_2,c_2\}$ & 2 & 66\\
$\{a_1,b,c_1\}$ & 1 & 69\\
$\{a_2,b,c_2\}$ & 1 & 69\\
$\{a_1,b,x\}$ & 3 & 65\\
$\{a_2,b,d\}$ & 3 & 66\\
\bottomrule
\end{tabular}
\caption{Seventeen bundles that cover each good other than $f$ exactly eight times.}
\label{pack}
\end{table}

Each of the seven goods other than $f$ lies in exactly 8 of the 17 bundles. So $8\,p(M\setminus\{f\})>17$. If $T=\{f\}$, then $r\ge p(S)=p(M\setminus\{f\})>17/8$. Otherwise $v_2(T)<v_2(\{f\})$, so also $p(f)>1$, and \eqref{all} gives $r+1\ge p(M)>17/8+1$. In both cases $r>17/8$.

Every division belongs to case (I) or (II), so there is no equilibrium for $2\le r\le17/8$.

\paragraph{Other values.} For the values in Table \ref{tab}, the case distinction shows that every $T\subseteq M$ satisfies $T=U$, $T=\{f\}$, $v_1(T)>v_1(U)$ or $v_2(T)<v_2(\{f\})$. Apart from this, the proof uses the values only through strict inequalities between the values of two bundles for the same agent. All values in the table are integers, so the two sides differ by at least 1. If each of the eight values of an agent changes by less than $1/8$, the difference of two bundle values changes by less than 1, and all these inequalities remain true.\qed

\paragraph{The idea behind the values.} In case (I) the values of agent 1 force upper bounds on prices: three bundles that cover $M$ cost at most 1 each. In case (II) the values of agent 2 force lower bounds: bundles of value above 64 cost more than 1, and a fractional packing of such bundles into $M\setminus\{f\}$ has the total weight $17/8$. The sizes $24,24,27,18,18,15$ split into two bundles of value 63, just below the threshold, while together with the good $x$ the fractional packing number exceeds 2. This difference leaves an interval of ratios that neither case reaches.

\section{Proof of Corollary \ref{cor}}\label{corproof}

The values allowed in Theorem \ref{main} form a nonempty open set, which gives the case $m=8$. Now let $m>8$. Take values $v_1,v_2$ allowed in Theorem \ref{main} for which different bundles have different values, for each agent; this excludes only finitely many hyperplanes. Add a set $E$ of $m-8$ goods. Give them positive values such that for each agent the total value of $E$ is smaller than every difference between the values of two different bundles of $M$. This is the extension used in \cite[Lemma 18]{at}. Suppose that $S$, $T$ and $p$ are an equilibrium of the larger market at the ratio $r$. Then $S\cap M$, $T\cap M$ and the prices of the goods in $M$ are an equilibrium of the market on $M$ at the ratio $r$: the budgets suffice, because prices are nonnegative, and if $X\subseteq M$ and $v_1(X)>v_1(S\cap M)$, then $v_1(X)>v_1(S\cap M)+v_1(E)\ge v_1(S)$, so $p(X)>r$. The same argument applies to agent 2. By Theorem \ref{main} there is no such $r$ in $[2,17/8]$. All conditions on the values are strict inequalities, so they hold on an open set. This proves the first statement.

For the second statement exchange the two agents and divide all prices and both budgets by $r$, so that the ratio becomes $1/r$.\qed

\paragraph{The conjectures in \cite{at}.} A nonempty open set of values contains generic ones, for which different bundles have different values for each agent. The scaling $v_i(M)=1$ used in \cite{at} does not change the equilibria. So Conjecture 7 there does not hold for any $m\ge8$. If the closures of the intervals of consecutive Pareto optimal divisions always met, an equilibrium would exist for all but finitely many ratios \cite[Theorem 5]{at}. So for each of these generic values Conjecture 6 does not hold either.

\section{An exact check of all divisions}

For a fixed division $(S,T)$ the conditions of an equilibrium together with $2\le r\le17/8$ are linear inequalities in the eight prices and $r$, some of them strict. The program
\begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/two-additive-agents-equilibrium}\end{center}
finds for each of the 256 divisions nonnegative rational multipliers, with sum 1 over the strict inequalities, for which the weighted left sides cancel and the weighted right side is at most 0. This contradicts the existence of a solution. The multipliers are verified in rational arithmetic. The check does not use the proof above, and it takes a few seconds.

The program also verifies two equilibria from the definition, at ratios just outside the interval. At $r=199/100$ there is one with $T=\{x,f\}$, and at $r=1063/500$ there is one with $T=\{f\}$. Their prices are listed in Table \ref{prices}.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccccc}
\toprule
$r$ & $a_1$ & $a_2$ & $b$ & $c_1$ & $c_2$ & $d$ & $x$ & $f$\\
\midrule
$\frac{199}{100}$ & $\frac{199}{800}$ & $\frac{199}{400}$ & $\frac{199}{400}$ & $\frac{199}{800}$ & $\frac{199}{800}$ & $\frac{199}{800}$ & $\frac{39}{160}$ & $\frac{121}{160}$\\[3pt]
$\frac{1063}{500}$ & $\frac{3189}{8500}$ & $\frac{3189}{8500}$ & $\frac{3189}{8500}$ & $\frac{1063}{4250}$ & $\frac{1063}{4250}$ & $\frac{1063}{4250}$ & $\frac{1063}{4250}$ & 1\\
\bottomrule
\end{tabular}
\caption{Equilibrium prices at one ratio below 2 and one above $17/8=1062.5/500$.}
\label{prices}
\end{table}

\section{Scope}

The result concerns exact equilibria. It does not concern approximate ones. The interval $[2,17/8]$ is not claimed to be the widest one for other values. Whether an equilibrium exists for almost every ratio with six or seven goods is open.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}